\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{researchdesk}
\newcommand{\RDTableHead}{\rowcolor{RDTable}}
\usepackage[unicode]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\title{Optimal classical strategies for four copies\\of the Mermin–Peres magic square game}
\author{Kenny Choi}
\date{2 January 2027}
\RDBylineNote{Independent researcher}
\RDKind{Preprint}
\RDVersion{v1.1}
\RDShortTitle{Four parallel magic squares}
\hypersetup{pdftitle={Optimal classical strategies for four copies of the Mermin–Peres magic square game},pdfauthor={Kenny Choi},pdfsubject={Preprint v1.1. Classical parallel repetition.}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\one}{\iota}
\newcommand{\F}{\mathrm F}
\newcommand{\bit}{\oplus}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\newleaf}{\clearpage}
\begin{document}
\maketitle
\begin{abstract}
In one magic square game Alice and Bob can win eight of nine cells without communication or entanglement. Playing twice, they can win both games on 66 of 81 question pairs by making some errors coincide. Playing separately gives only 64. We prove that, for four independent uniform games, grouping them into two pairs gives the exact maximum of $66^2=4{,}356$ wins out of $6{,}561$. Every optimal deterministic strategy uses a fixed pairing, even though each answer may depend on all four local questions. Either player's table determines the other. We give two computer-assisted proofs, one using translated planes of questions and one using deletions.
\end{abstract}

\section{Can four copies improve on two pairs?}
Alice receives a row of a three-by-three square and gives three bits of even parity. Bob receives a column and gives three bits of odd parity. They win if the bits at the intersection agree. Nine wins would give one square with both even and odd total parity. Eight are possible. For example, take Alice's rows to be $000,000,110$ and Bob's columns all $001$. Only the bottom right cell fails.

Now play four times. With $D=\{0,1,2\}$, Alice receives $x\in D^4$ and Bob receives $y\in D^4$, independently and uniformly. They have no communication or entanglement. Each line $A_i(x)$ or $B_i(y)$ has the required parity and may use its player's entire question. The score $W$ counts pairs satisfying
\[
               A_i(x)_{y_i}=B_i(y)_{x_i}\qquad\text{for every }i.
\]
Fixing private and shared randomness independent of the questions gives deterministic tables. A randomized score is an average of their scores.

Araújo, Hirsch and Quintino \cite[\S4.1, p.~9]{AHQ} found the two-copy optimum $66/81$ and gave the four-copy lower bound $66^2/9^4$. Can unrestricted classical play beat this score? Can a deterministic strategy without a fixed pairing tie it?

\begin{RDHighlight}
\begin{theorem}[Value, computer-assisted]\label{value}
The maximum is $66^2=4{,}356$ wins among $9^4=6{,}561$ question pairs. The classical value is $484/729$.
\end{theorem}
\begin{theorem}[Equality, computer-assisted]\label{classification}
Precisely $2{,}293{,}235{,}712$ labelled deterministic table pairs attain the maximum. Each splits into two fixed blocks of two copies. The answers in each block use only its own questions. All belong to the paired family of \S\ref{blocks}, a single orbit under relabellings and common bit changes preserving the players' roles. Either player's optimal table determines the other uniquely.
\end{theorem}
\end{RDHighlight}

Proof I (\S\S\ref{planes}--\ref{count}) asks whether Alice can use the same answer on two sets of Bob questions. Proof II (\S\S\ref{rect}--\ref{grid}) counts how often each bit occurs. Equality forces the players to coordinate their errors by inverse maps of a three-by-three grid. Both proofs use the construction and parameter recovery in \S\S\ref{blocks} and \ref{count}. The conclusion concerns exact equality at four copies. Section~\ref{scope} explains why the distinction matters at three.

This revision of \cite{four} clarifies the exposition and the steps for reproducing the computations. The results and verification code are unchanged (\S\ref{checks}).

\newleaf
\section{The paired strategies}\label{blocks}
To win twice, arrange that the two failure events share a condition $y_i=\pi(x_j)$. Bob knows the left side and Alice the right. They can arrange the overlap without testing that condition themselves.

Match the four copies in pairs and direct each edge. On $i\to j$ choose $a,b\in D$ and a permutation $\pi$ of $D$. Write $e_r$ for a unit vector, $\one$ for all ones and $\bit$ for addition modulo two. Use the lines below, with positions numbered $0,1,2$ from the left.
\begin{RDTable}
\setlength{\tabcolsep}{14pt}
\begin{tabular}{cll}
\RDTableHead
\textbf{Copy}&\textbf{Alice}&\textbf{Bob}\\ \hline
$i$&$\one\bit e_{\pi(x_j)}$ if $x_i=a$, else $000$&$e_a$\\
$j$&$\one\bit e_b$&$e_{\pi^{-1}(y_i)}$ if $y_j=b$, else $111$\\ \hline
\end{tabular}
\end{RDTable}

The failures in $i$ and $j$ respectively are
\[
    \{x_i=a,\ y_i=\pi(x_j)\},\qquad
    \{y_j=b,\ y_i=\pi(x_j)\}.
\]
Each event has size nine and they overlap on three pairs, leaving $81-9-9+3=66$ wins. Independent blocks give $66^2$. At fixed $y$ a block wins on six Alice questions if $y_j=b$ and on eight otherwise. This observation will determine our choice of planes.

For example, take $1\to2$, $a=b=0$ and $\pi$ the identity. At $(x_1,x_2)=(0,1)$ Alice gives $101$ and $011$. Bob's first line is $100$. Copy 1 fails at $y_1=1$. Copy 2 fails only at $(y_1,y_2)=(1,0)$, already a loss on copy 1.

\subsection*{Symmetries and parameters}
We can permute the copies. In each copy we may independently permute the row and column questions, permuting the corresponding positions in the other player's lines. Finally choose a binary $3\times3$ matrix $M_i$ with every row and column even. Add row $x_i$ to Alice's line and column $y_i$ to Bob's. Both intersection bits change by the same amount. The upper left $2\times2$ submatrix is free and forces the rest, giving 16 matrices per copy.

Call the displayed strategies with these matrix changes the \emph{paired family}. Copy permutations act transitively on directed matchings. On each edge, the two special symbols and the bijection can be set independently by relabelling $x_i,y_j$ and the two alphabets $x_j,y_i$. Hence this family is a single orbit. Its parameter count is
\begin{equation}\label{lowercount}
          (3\cdot 2^2)(3^2\cdot 6)^2\,16^4 = 2{,}293{,}235{,}712 .
\end{equation}
On a source $i$, Bob's answer uses only $y_i$ and Alice's answer at $x_i=a$ uses $x_j$ to choose a forbidden column. On a target $j$ the roles reverse. The inverse permutations make the failures coincide when both special symbols occur. Section~\ref{count} proves that one table recovers all parameters.

\subsection*{Why classify the optimizers?}
Márton et al.\ \cite[preprint, Table III]{MB} list 66 for two copies and flag 528 for three as heuristic. Their communication-assisted column concerns a different game. The three-copy preprint \cite[Theorems 1 and 2]{three} proves $528=66\cdot8$ but finds $1{,}024$ classes even under its full group of local relabellings with roles fixed. An optimal answer there can use all three local symbols (\S\ref{scope}). Neither proof below assumes that preprint's results.

\newleaf
\section{Proof I. A plane that preserves every pairing}\label{planes}
For $S\subseteq D^4$, let $K(S)$ be the optimum with all 81 Alice questions and Bob restricted to $S$. Identify $D$ with the field $\F_3$. Translating $S$ permutes the column symbols and the corresponding entries of Alice's lines, so summing any fixed strategy's scores over all translations gives
\begin{equation}\label{average}
                    |S|W\le 81K(S).
\end{equation}
Every Bob question occurs $|S|$ times, counting translations with multiplicity. We use
\[
 P=\{(s,t,s+t,s+2t):s,t\in\F_3\},\qquad Q=P+e_4,\qquad T=P\cup Q .
\]
Any two of the four linear forms are independent. Thus every pair of columns of this nine-row array lists all of $D^2$ once, the strength-two property of an orthogonal array \cite{Bush}. The planes are disjoint since $e_4$ lies outside $P$. Every translate has the same projection property. In particular, whatever the matching, the two target symbols on Bob's side run through $D^2$. By \S\ref{blocks} each paired strategy wins $(6+8+8)^2=484$ times on the plane. A strategy optimized for this plane alone can gain five wins. A second plane will remove that freedom.

\subsection*{Which Bob answers give the same score?}
Index the nine points by $3s+t$ in ordinary integer notation. For a copy $i$, let $b_r\in\F_2^9$ record Bob's intersection bit at row $r$ across the points. Legality says $b_0\bit b_1\bit b_2=\one$. Evaluating an even line at the nine column symbols of copy $i$ gives an injective linear map $L_i$ with image $E_i$ of size four. Translating the plane changes the map by permuting positions in a line and leaves the image unchanged.

Fix Bob's answers and let $s(B)$ be Alice's best score on the plane. Adding any element of $E_i$ to $b_r$ permutes Alice's four agreement masks at row $r$. The score depends only on the classes modulo $E_i$. Three classes admit legal representatives exactly when they sum to $[\one]$. For a \emph{canonical lift}, take the least integer masks in the first two classes and force the third by parity.

Each quotient has $512/4=128$ classes. Row permutations allow us to sort each triple on a single plane. Of $128^2$ legal ordered triples, one is constant and $3\cdot127$ have exactly two equal entries. There are $1+127+(128^2-382)/6=2{,}795$ sorted triples per copy.

\subsection*{Enumerating high scores}
A profile chooses a sorted triple in each copy. For $k$ selected copies let $h_k$ sum, over their $3^k$ row tuples, the largest intersection size of the $4^k$ choices of agreement masks. Each row tuple has $3^{4-k}$ continuations. Alice may choose new lines at each continuation, but none can beat that tuple's maximum. Hence $s(B)\le3^{4-k}h_k$.

To find every profile scoring at least 480, take one graph part per copy, with sorted triples as vertices. Join two vertices in different parts when $9h_2\ge480$. Every qualifying profile is a four-clique. For each triangle on the first three parts try every common neighbour in the fourth. Require $3h_3\ge480$ on the triangle and evaluate $h_4=s(B)$ exactly.

For row representative $b$ and even line $u$, the agreement mask is $\one\bit b\bit L_i(u)$. Intersect by bitwise AND. Cache the $4^3$ masks at each row triple. For each fourth-row class take the largest population count over all cached masks and all four lines at each triple, then sum. Add the three class contributions with multiplicity. Any representative gives the same set of masks.

\newleaf
\section{Why two planes suffice}\label{align}
The graph search (\file{clique.cpp}) finds 59,675 edges per pair of parts, 553,545,265 four-cliques and 11,094,853 profiles passing the three-part test. The last row counts distinct row orders per profile, multiplying the permutation counts of the four triples.
\begin{RDTable}
\setlength{\tabcolsep}{14pt}
\begin{tabular}{lrrrr}
\RDTableHead
\textbf{Single-plane optimum}&489&484&483&480\\ \hline
Sorted profiles&12&270&108&216\\
Orders per profile&162&324&324&324\\ \hline
\end{tabular}
\end{RDTable}
In \file{spectrum.cpp} start instead with odd columns. In each copy fix Bob's word to $100$ at two points with distinct symbols. A common matrix change realizes any two even column differences, forcing the third to be their sum. Try all $4^7$ assignments at other points and sort classes. Extend prefixes one copy at a time, retaining inclusion-minimal unions of losses per row tuple. Containment persists under any common continuation. The same bound $3^{4-k}h_k$ gives the identical 606 profiles and scores.

Thus $K(P)=489$, giving only $W\le4{,}401$ by \eqref{average}. To reach 969 on $T$, one plane must permit more than 484, hence 489. The other must permit at least $969-489=480$. This explains the cutoff. Either plane may come first.

\subsection*{Restoring all relative labels}
Sort the 489 profile by a row permutation applied to \emph{both} planes. Try every distinct ordering of the other profile. For each ordered triple take a legal lift as above. Any other legal lift differs, in that copy, by
\begin{equation}\label{lift}
                \big(L_i(u),L_i(v),L_i(u\bit v)\big)
\end{equation}
for arbitrary even lines $u,v$. The differences lie in $E_i$ and sum to zero. Injectivity gives the displayed form, and every such choice works. This also covers permutations of equal classes. Apply one common matrix change to fix the first lift globally. The partner retains all $4^2=16$ choices per copy, evaluated on its own translated symbols.

For each $x$, retain the sets $R_x,S_x$ of \emph{all} maximizing answers for the two chosen lifts, with the partner's row order restored. Let $d(x)$ collect the four line changes from \eqref{lift} at $x$. A common maximizer exists precisely when
\begin{equation}\label{match}
       d(x)\in R_x\bit S_x=\{r\bit s:r\in R_x,\ s\in S_x\}.
\end{equation}
If the plane optima are $p,q$, a target $m$ permits at most $p+q-m$ failures of \eqref{match}. Each failure costs at least one integer win, even if both individual maxima are sacrificed.

For example let the two freely chosen changes on a copy be $110$ and $101$, so the third is $011$. On $P+e_1$ the first coordinate has symbol $s+1$, so its first change is read at $s+1$. At $s=1$ its bit is zero, whereas reading it at $s$ would give one. It is the \emph{line} that can be compared across planes. Its nine-bit evaluation depends on the plane.

\subsection*{The finite incompatibility test}
In each copy discard any of the 16 choices that already fails too often on projection to that copy. A failed projection implies a full failure. Successful projections may use incompatible witnesses. Test every product of surviving choices by \eqref{match} on full answers.

For each direction at $m=969$, \file{align.cpp} tests $12(12\cdot162+594\cdot324)=2{,}332{,}800$ comparisons. There are 1,980 survivors and 1,980 joint choices. All exceed their budgets by at least 15 failures. This margin concerns only survivors. Passing would not prove attainability. Hence $K(T)=968$, attained by pairing. Now \eqref{average} gives $W\le81\cdot968/18=4{,}356$, proving Theorem~\ref{value}.\hfill$\square$

\newleaf
\section{At equality one reply must work on every plane}\label{exact}
For the rest of Proof I suppose that $W=4{,}356$. Equality in the average \eqref{average} for $T$ forces equality in every summand. For any coset $C$ of $P$ write $w(C)$ for the \emph{actual} number of wins on it. The cosets $C,C+e_4,C+2e_4$ are distinct. Every pair in this cycle is a translate of the pair used in \S\ref{align}. Their three pair sums are all 968. Subtracting gives
\begin{equation}\label{triangle}
                 w(C)=w(C+e_4)=w(C+2e_4)=484 .
\end{equation}

\begin{lemma}\label{saturation}
On each coset, with Bob's table fixed at the optimum under consideration, Alice can win at most 484 times. At each question her actual answer maximizes wins on all nine cosets simultaneously.
\end{lemma}
\begin{proof}
For the given Bob table each plane optimum is at least 484 by \eqref{triangle}, hence is 484 or 489. Translate any suspect pair back to $P,Q$. Repeat \eqref{match} at target 968 with a 489 side and a partner of optimum at least 484. The partner cutoff uses all three translates in \eqref{triangle}. The target alone would only imply $968-489=479$. In each direction \file{align.cpp} now tests 1,073,088 comparisons. The 1,980 joint choices surviving projection exceed their budgets by at least 14. This excludes 489. The sum of 81 individual maxima on each coset is therefore attained. No individual term can fall short.
\end{proof}

\subsection*{A central plane and eight extensions}
The nine cosets can be written $P$ and $P\pm e_i$ for $1\le i\le4$. Indeed a nonzero point of $P$ cannot vanish in two coordinates, so differences of distinct listed shifts do not belong to $P$. The cosets account for all 81 questions.

Normalize the central Bob restriction on $P$ by sorting the classes and choosing the legal lift in \S\ref{align}. This is one global row relabelling and one matrix change per copy. Exactly 270 central profiles need consideration. For each of the other cosets try every sorted 484 profile in every distinct row order. By enumeration each has 324 orders. There are $270^2\cdot324=23{,}619{,}600$ comparisons per coset before choosing the lifts.

The lemma makes the loss budget zero. Two questions now determine all relative label changes. Choose
\[
 d_0\in R_{0000}\bit S_{0000},\qquad d_1\in R_{1111}\bit S_{1111}.
\]
Each word contains four even lines. In coordinate $i$, the change at $x$ must be the $i$th line of $d_0,d_1$ or $d_0\bit d_1$ according as $x_i$ is $0,1$ or $2$, by \eqref{lift}. Conversely these words specify a legal change. Thus the two tests choose candidates without searching $16^4$ lifts for every comparison. All ties in both sets are retained.

For example the four line changes at input $0120$ must be
\[
             \big((d_0)_1,\ (d_1)_2,\ (d_0)_3\bit(d_1)_3,\ (d_0)_4\big).
\]
The two initial questions determine the change. We must still compute the entire set of possible common answers at $0120$. In particular choosing one maximizer once and for all on the central plane could incorrectly exclude a partner.

\subsection*{Why the central plane is enough}
Bob's choices on the eight cosets use disjoint questions. They must all admit the \emph{same} Alice answer at each $x$. Pairwise compatibility with the centre could use a different tied answer for each partner. We must intersect all eight sets.

\newleaf
\section{Completing and counting the strategies}\label{count}
For each candidate keep $R_x\cap(S_x\bit d(x))$ at every $x$, translating each member of $S_x$ by the word $d(x)$. Reject any empty set. Merge only identical literal Bob restrictions on that coset. Take every product of the eight lists. The intersection at each $x$ must be nonempty by Lemma~\ref{saturation}. This suffices too. Choose one member per $x$ and each of the nine cosets contributes 484.

The computation in \file{equality.cpp} gives the following two patterns. The middle columns count lists of each length among the eight, per central profile. There are no other lengths.
\begin{RDTable}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{rrrrr}
\RDTableHead
\textbf{Profiles}&\textbf{Length 0}&\textbf{Length 2}&\textbf{Length 4}&\textbf{Successes per profile}\\ \hline
216&6&2&0&0\\
54&0&4&4&2\\ \hline
\end{tabular}
\end{RDTable}
Of $54\cdot2^4\cdot4^4=221{,}184$ products, 108 succeed. All 81 intersections in each success are singletons. Thus there are 108 normalized table pairs.

To see why the intersection matters, suppose $R_x=\{r,s\}$. One extension could allow only $r$ and another only $s$. Each passes its own test against the centre, but no Alice table can serve both. The singleton check concerns the full intersection, after all extensions have been chosen.

\subsection*{Undoing the normalization}
Record the original order of the central classes. Sort stably, breaking ties by original row index. The sorted lift differs from the canonical lift by a unique choice in \eqref{lift} per copy. The order and these changes invert the normalization on \emph{every} question. So the number of labelled pairs is at most
\[
                 108\cdot324\cdot16^4=2{,}293{,}235{,}712 .
\]
This is an encoding bound. We need no stabilizer assumption. Counting all $6^4$ sorting permutations separately would overcount repeated classes.

\subsection*{Recovering a directed pair from Alice alone}\label{recover}
In the family of \S\ref{blocks}, the source copies $i$ are exactly those for which Alice's line varies at fixed $x_i$. The only such value is $a$ and the only other coordinate on which it depends is $j$. As $x_j$ varies, three distinct even lines occur. The missing fourth even line is row $a$ of $M_i$, since the unshifted set omits $000$. Subtract that row to recover $\pi$. The three lines on copy $j$, one per $x_j$, have XOR $\one\bit e_b$ since the columns of $M_j$ are even. This recovers $b$. Subtracting the known unshifted lines recovers every row of both matrices.

Thus \eqref{lowercount} counts distinct Alice tables. This argument depends only on the paired family. In Proof I its count meets the encoding bound, exhausting the optimal pairs. Exchanging players and complementing all bits preserves play and interchanges the two ends of each directed block, with $\pi$ inverted and the matrices transposed. Bob's table therefore also determines Alice's. Against either optimal table, any other deterministic reply loses at least one win, since it would otherwise give a second optimal pair. This proves Theorem~\ref{classification}.\hfill$\square$

\newleaf
\section{Proof II. Restriction and deletion}\label{rect}
We prove both theorems again. When a test fails on a few questions, how much of the remaining score must disappear with them? A bound sensitive to those deletions will suffice even if we forget which questions were lost.

Let $U_k(m,n)$ bound the number of wins for $k$ copies on \emph{any} rectangle $X\times Y$ with $|X|=m$, $|Y|=n$, where $X,Y\subseteq D^k$. Any partial strategy extends by arbitrary legal answers, so the full-game bound caps all entries. Swapping roles and complementing every bit allows a symmetric table. Start with $U_1(m,n)=\min(mn,8)$.

\subsection*{A restriction principle}
Fix one coordinate of each question, say at row $i$ and column $j$. Let $u,v$ be the sizes of the corresponding input groups. Removing the fixed coordinate leaves distinct tuples within each group. Suppose the pairs passing this coordinate split into disjoint rectangles of sizes $m_\ell\times n_\ell$. For $U=U_{k-1}$ their contribution is at most
\[
                 \min\Big\{U(u,v),\ \sum_\ell U(m_\ell,n_\ell)\Big\}.
\]
The first bound ignores this test. The second allows separate continuations on each rectangle. In any finite all-win game one can group the inputs by their answers in the selected coordinate and use a rectangle for each accepting answer pair. The price is the loss of consistency between rectangles.

Here a passing pair shows two ones or two zeros. If $a$ Alice lines and $b$ Bob lines show a one at the intersection, the bound is
\begin{equation}\label{cell}
             H(u,v,a,b)=\min\{U(u,v),U(a,b)+U(u-a,v-b)\}.
\end{equation}
The row group sizes $u_i$ sum to $m$, the column sizes $v_j$ to $n$, with each part at most $3^{k-1}$. Maximize over both sorted partitions. Sorting permutes the questions, including the missing ones. The bound must hold uniformly over all such sets.

\subsection*{Counting legal lines}
Let $A_{ij}$ count ones at position $j$ among the $u_i$ Alice lines and $B_{ji}$ at position $i$ among the $v_j$ Bob lines. From here through \S\ref{counts}, $A,B$ denote counts. We store Bob’s counts with the column index first. For $r$ even lines, the possible count triples $z\in\{0,\ldots,r\}^3$ are exactly those with
\[
            s=\sum_j z_j\ \text{even},\qquad 2\max_j z_j\le s\le 2r .
\]
The multiplicity of $\one\bit e_j$ is $s/2-z_j$ and that of $000$ is $r-s/2$. For odd lines complement the counts relative to $r$. For each Alice matrix maximize $\sum_i H(u_i,v_j,A_{ij},B_{ji})$ separately over the legal triple in each column $j$. Sum the maxima and maximize over Alice and all size partitions. This relaxation allows a different continuation on each rectangle.

Skip a partition if $\sum_{i,j}U(u_i,v_j)$ cannot improve the current maximum. Stop at a valid full-game cap since the entry will be capped anyway. These shortcuts bound a score. To find \emph{all} count pairs that beat a target, we need a different test.

\newleaf
\section{Three copies with missing questions}\label{filter}
The recursion gives $U_2(9,9)=66$ and, without further information, 540 at three copies. The following improvement will matter even at four omissions.
\begin{lemma}\label{del}
After deleting any $t$ questions on one side of the three-copy game, keeping the other side full, at most $528-11t$ wins remain for $0\le t\le4$.
\end{lemma}

\subsection*{Filtering a hypothetical violation}
Delete from Alice. A violation requires \eqref{cell}, summed over the nine cells, to exceed the target for \emph{each} choice of coordinate. Fix an Alice count matrix. With $v_j^*$ the best bound for column $j$, retain every Bob option of value $w$ there with $w+\sum_\ell v_\ell^*-v_j^*>528-11t$. Test the sum for every product of retained options. A column below its own maximum can still occur in a violation.

Every surviving count pair passes one of two tests in \file{direct.cpp}. In type $\mathrm P$ a reference square has legal Bob columns and one odd row, called active. Alice agrees off that row and differs in one position on each input there. Bob departs from the reference on at most $h_{\mathrm P}$ complete inputs. Type $\mathrm Q$ reverses the roles, with legal Alice rows, one active even column and at most $h_{\mathrm Q}$ changed Alice inputs.

\begin{RDTable}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{rrrrrr}
\RDTableHead
$t$&\textbf{Target}&$h_{\mathrm P}$&$h_{\mathrm Q}$&\textbf{Assigned $\mathrm P$}&\textbf{Assigned $\mathrm Q$}\\ \hline
0&528&2&2&20,784&15,744\\
1&517&2&1&6,944&5,520\\
2&506&1&0&2,640&2,160\\
3&495&1&---&496&0\\
4&484&0&---&112&0\\ \hline
\end{tabular}
\end{RDTable}
Assign $\mathrm P$ first. A dash means $\mathrm P$ suffices. At $t=3$ the three sorted shapes $(6,9,9),(7,8,9),(8,8,8)$ yield 400, 96 and zero survivors respectively.

Try all $4^3$ reference squares per direction. The distance to a fixed bit is a count or its complement. On the reference side distinct legal words differ twice, so half the total distance counts changed inputs. Require zero distance off the other side's active line and total distance on it equal to its group size. Each word there differs at least once by parity. Thus \emph{every} realization fits, with the changes at arbitrary positions after undoing the size permutations.
\subsection*{A separate check at three and four omissions}
Let $k$ count the fewest Bob answers to change in this coordinate to make his word depend only on its own symbol. Sum nine minus the largest word multiplicity over the three symbols. Using just $U_2$ and \eqref{cell}, \file{distance.cpp} tests all $220^3$ triples of multiplicity vectors, maximizing Alice's counts row by row. A violation forces $k=0$ at $t=4$. At $t=3$ it rules out $(8,8,8)$ and forces $k=0$ except that $(6,9,9)$ allows $k=1$. Two coordinates of shape $(6,9,9)$ would force the three distinct omissions to exhaust the third symbol, giving $(8,8,8)$ there.

Replace Bob's words by the nearest fixed columns. Choose one odd row per square, guaranteed by parity, and ignore tests on other rows. An Alice question hitting $j$ chosen rows wins at most $2^j3^{3-j}$ times, since her even line misses at least one column on each. These bounds sum to $8^3=512$. The smallest are 8 once and 12 six times, leaving at most 480 or 468 after three or four omissions. Restoring the one possible change at $t=3$ adds at most nine wins, one per input hitting that chosen row. Both violations are impossible.

\newleaf
\section{Exhausting the surviving strategies}\label{replay}
If at least two coordinates have type $\mathrm P$, put them first. Otherwise exchange the players and complement their bits, including the references. The majority is now $\mathrm P$, its change limit is the original $h_{\mathrm Q}$, and the deletions are on Bob's side. This exchange is needed only for $t\le2$. Relabel each active row or column as zero. Work throughout with differences from the common reference square in each coordinate. The intersection bits agree exactly when their differences agree.

In $\mathrm P$, Alice's difference is zero off the active row and a freely chosen singleton on it. Bob's difference is zero except for up to two complete inputs, where it has mask $3,5$ or $6$ (bit $r$ denotes row $r$). In a possible last $\mathrm Q$, Bob uses a singleton on the active column and zero elsewhere. Allow Alice \emph{every} even difference on that copy at every input. This drops the minority change limit and can only increase the bound.

\subsection*{Enumerating the changes on Bob's side}
Encode $y$ by $y_1+3y_2+9y_3$. Put zero changes at absent Bob inputs. Order the $\mathrm P$ copies by decreasing number of changes. All permutations below transport the omissions too.

If the first list is nonempty and all three copies are $\mathrm P$, permute Bob's symbols to send a changed position to $000$. In the mixed case choose a change with least $y_3$ and send its first two symbols to zero. It is then the first change in integer order. This leaves the third active column fixed. In either case the singleton choices on Alice's active rows relabel freely.

In each $\mathrm P$ coordinate, exchanging the two inactive rows swaps masks 3 and 5 and fixes 6. This does not move Bob inputs. Require the first mask among 3 and 5, if present, to be 3. Before the restriction on the first position there are
\[
           1+27\cdot2+\binom{27}{2}\cdot5=1{,}810
\]
lists. With two positions the allowed sequences are $33,35,36,63,66$. In the all-$\mathrm P$ case a first list of length two starts at zero. The second position and mask sequence give $26\cdot5=130$ choices. For each second list of length zero, one or two the third list has 1, 55 or 1,810 choices respectively. Thus the largest list has size two in
\[
             130\big(1+54\cdot55+1{,}755\cdot1{,}810\big)=413{,}337{,}730
\]
cases. The filter and replay both use the limits in \file{limits.hpp}.

The maximum ranges over missing sets of the given size. The permutation sending a change to $000$ can move an omission originally at $000$. It need not preserve any one missing set.

\subsection*{Three coordinates of the same type}
For fixed $x$, start with all 27 Bob positions and toggle those where Alice's singleton changes the queried bit, then those where Bob changes it. Two flips restore agreement. Intersect the three resulting sets, maximizing over Alice's allowed choices separately for each complete $x$. To omit $t$ Alice questions, subtract the $t$ smallest individual maxima. The enlarged family leaves Alice free at each input. The omitted questions can be filled with any allowed replies before taking this maximum.

If Bob has the omissions, extend by unchanged columns on those inputs. All eight Alice questions with no active row win at each added input. Thus the best full bound with the same change limit minus $8t$ bounds this case.

\newleaf
\section{The mixed case and the final estimate}\label{last}
With types $\mathrm P,\mathrm P,\mathrm Q$, Bob places a singleton at each of the nine positions with $y_3=0$. The three fibres $S_0,S_1,S_2$ partition these positions, allowing empty parts. Extend arbitrarily at missing Bob positions and remove them when scoring. Permuting $x_3$ transports Alice's three groups, their choices and any omissions, leaving the first two Bob masks unchanged. Thus we may sort the fibre masks. For disjoint nine-bit masks $a\ge b$ require $b\ge(511\bit a\bit b)$, the third mask. This gives 3,281 partitions.

For $x_3=r$ let $O$ be the intersection for the first two copies with any missing Bob positions removed. If $F$ is the set on which Alice's third difference flips the requested bit, the win count is
\[
                         |O\setminus(F\mathbin{\triangle} S_r)|.
\]
Here $\triangle$ is symmetric difference and $S_r$ lies in the low nine positions. For each fibre and $(x_1,x_2)$ maximize over the first two choices and the four even third differences. Sum over the three fibres and subtract the smallest individual maxima for Alice deletions. Both minima may lie in one group. For Bob deletions enumerate every allowed omission mask.

For each original majority type maximize over all change counts up to its limit. The first row below bounds only strategies surviving the strict filter.
\begin{RDTable}
\setlength{\tabcolsep}{11pt}
\begin{tabular}{lrrrrr}
\RDTableHead
\textbf{Omitted questions}&0&1&2&3&4\\ \hline
Bound after the strict filter&528&516&504&484&468\\
Unrestricted upper bound&528&517&506&495&484\\
Example without the filter&528&516&504&492&476\\ \hline
\end{tabular}
\end{RDTable}
Every violation would appear in the first row, which never exceeds the second. This proves Lemma~\ref{del}. To see why the first row is conditional, combine a block and a square losing one cell. The block's six or eight wins per Alice question multiply by two or three. Delete the three inputs with 12 wins each, then one with 16.\hfill$\square$

\subsection*{Back to four copies}
Form $U_3$ by \S\ref{rect} with cap 528. At four copies take Alice count rows $(0,0,0)$, $(0,0,0)$, $(6,24,24)$ and Bob columns $(3,3,21)$, $(0,0,27)$, $(0,0,27)$. Before tightening, \eqref{cell} gives
\[
 \begin{pmatrix}
 504&528&528\\
 504&528&528\\
 252&504&504
 \end{pmatrix}
 \qquad\text{with sum}\quad4\cdot504+4\cdot528+252=4{,}380 .
\]
The lower left cell uses $U_3(6,21)+U_3(21,6)$. Each 504 comes from $(24,27)$ or its transpose. Replacing those four entries by 495 already takes this example down to 4,344.

Tighten all entries $(27-t,27)$ and their transposes by the lemma. For each Alice count $a$ put
\[
           d(a)=\min_{0\le b\le27}\big(528-H(27,27,a,b)\big).
\]
This is nonnegative and ignores Bob's consistency, so the sum of $d$ over Alice's nine counts is a lower bound on the deficit from $9\cdot528$. Each row is determined by four multiplicities summing to 27. Sort the $\binom{30}{3}=4{,}060$ possibilities by their three-term deficit. Break a sorted loop only when the partial deficit exceeds $396=9\cdot528-4{,}356$. For the remaining 106,099,584 ordered matrices \file{direct.cpp} maximizes the three columns as in \S\ref{rect}. The maximum bound is 4,356. This proves Theorem~\ref{value} again.\hfill$\square$

\newleaf
\section{Equality in the deletion bound}\label{counts}
Counts of 0 and 27 fix bits on every input. What can we infer from the remaining counts?

Select any of the four copies. To put the two count matrices in the same orientation, write $C_{rc}=A_{rc}$ and $D_{rc}'=B_{cr}$ for the counts in cell $(r,c)$ from \S\ref{rect}. Write $H_*(u,v)=H(27,27,u,v)$ with the \emph{entire} tightened $U_3$ from \S\ref{last}, including its interior entries. Every optimum induces a count pair satisfying
\begin{equation}\label{necessary}
       \sum_{r,c}\big(528-H_*(C_{rc},D'_{rc})\big)\le396 .
\end{equation}

\begin{lemma}[Count patterns]\label{patterns}
Among all legal count pairs the following list is exact for \eqref{necessary}, always with equality. Choose a binary square $M$ with odd columns and a single odd row $a$. Set $D'=27M$ and $C=D'$ off row $a$. On that row take
\[
                 C_{ac}=27M_{ac}+(1-2M_{ac})n_c,\qquad
                 n_c\ge5,\qquad \sum_c n_c=27 ,
\]
with integer $n_c$. Include also the images $(27-(D')^\top,27-C^\top)$, with entrywise subtraction.
\end{lemma}
\begin{proof}
By \S\ref{last}, for each of the 106,099,584 surviving matrices even the three best column scores sum to at most 4,356. To satisfy \eqref{necessary} their sum must equal 4,356 and \emph{every} column must maximize. The program \file{retained.cpp} takes the full product of tied choices. The strict violation test in \S\ref{filter} had no such equality to exploit.

For a second enumeration, fix Bob's three counts down each of two columns. In row $r$ maximize the sum of the three cell bounds over all legal Alice rows and an arbitrary third Bob count. This drops consistency of the third column. Keep prefixes whose three maxima sum to at least 4,356. The program \file{opposite.cpp} completes 740,176 such prefixes with all 4,060 legal third columns and optimizes the Alice rows again. Among the 4,416 qualifying Bob matrices, 4,368 have unique replies in counts. The other 48 have 91 choices in one row and a unique choice elsewhere.

Both lists agree entry by entry with the stated set (\file{compare\_counts.py}). Parity gives $3\cdot16=48$ squares $M$. Subtracting five from each frequency gives $\binom{14}{2}=91$ triples. Only one matrix has an interior count, distinguishing the orientations. Thus there are $2\cdot48\cdot91=8{,}736$ patterns.
\end{proof}

\subsection*{From counts to the actual answers}
In the first orientation Bob always uses the indicated column of $M$. Alice agrees with $M$ on the two inactive rows. Each of her 27 words on row $a$ has odd distance from that odd row, hence distance at least one. The sum of these distances is $\sum_c n_c=27$. Every word therefore has distance exactly one. This conclusion holds even where some other copy loses. It uses only necessity of the list for actual optima. Section~\ref{consequences} determines which patterns extend.

\subsection*{How tight must the deletion bounds be?}
Raise one cap and its transpose at a time. The last two rows give the largest caps preserving each conclusion of the relaxation (\file{stress.cpp}).
\begin{RDTable}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{lrrrr}
\RDTableHead
\textbf{Omitted questions}&1&2&3&4\\ \hline
Cap in Lemma~\ref{del}&517&506&495&484\\
Same 8,736 pairs&518&507&496&484\\
Same maximum of 4,356&519&508&497&485\\ \hline
\end{tabular}
\end{RDTable}
At $23\times27$, a cap of 485 adds 144 count pairs in the relaxation alone.

\newleaf
\section{Why each player controls two copies}\label{balance}
Apply the preceding argument to every coordinate of the same optimal strategy. In a copy $i$ of the first type Alice determines the single forbidden column. In a copy $j$ of the other type Bob determines the single forbidden row. The corresponding failure events are exactly
\begin{equation}\label{events}
 \{x_i=a_i,\ y_i=g_i(x_{-i})\},\qquad
 \{y_j=b_j,\ x_j=h_j(y_{-j})\}.
\end{equation}
Call these copies controlled by Alice and Bob respectively. Each function is allowed to depend on all three remaining local symbols. A trigger is the symbol $x_i$ or $y_j$ tested against its special value in \eqref{events}. A trigger is active when the test holds.

Fix all four triggers. Write $X$ for Alice's remaining symbols and $Y$ for Bob's. There are 81 pairs $(X,Y)$. With $p$ Alice triggers active, for each $X$ one value is forbidden at each of $p$ distinct positions of $Y$. Thus ignoring Bob's constraints leaves exactly $81(2/3)^p$ pairs. There is a symmetric bound for Bob. By exchange and complementation we need only consider four, three or two Alice-controlled copies.

\subsection*{Excluding a majority}
If Alice controls all four, summing over triggers gives $(2\cdot3+2)^4=4{,}096$. For three against one, $X$ is a single symbol and $Y\in D^3$. When Bob is inactive the contribution is
\[
                  2(8\cdot81+12\cdot54+6\cdot36+24)=3{,}072.
\]
With Bob active, the cases of zero, two and three active Alice triggers respectively contribute at most $8\cdot54$, $6\cdot36$ and $24$.

There are 12 remaining trigger choices, each with one active on each side. Each contributes 27 plus the overlap of two loss sets of size 27. Group the choices into four triples by fixing the two inactive Alice symbols in increasing position order. Within a triple Bob uses the same $X=h(Y)$ because his questions at given $Y$ are unchanged. The three possible Alice positions define three functions $g_1,g_2,g_3$ of $X$. For fixed $Y$ the overlap summed over this triple is the number of entries of $Y$ equal to the corresponding entries of
\[
                        (g_1(X),g_2(X),g_3(X)),\qquad X=h(Y).
\]
There are only three possible words. At most three of the 27 choices of $Y$ match everywhere. The sum is at most $3\cdot3+24\cdot2=57$. Consequently the score is at most
\[
             3{,}072+432+216+24+12\cdot27+4\cdot57=4{,}296 .
\]
This proves that each player controls two copies.

\subsection*{The balanced case}
Order the copies so Alice controls 1 and 3 and Bob controls 2 and 4. Relabel the special symbols as zero. Then $X=(x_2,x_4)$ and $Y=(y_1,y_3)$ range over two three-by-three grids. For each player the trigger pair has four choices with no active position, four with one and one with both. The cases with neither side active contribute $16\cdot81=1{,}296$, and those with just one side active contribute $2(16\cdot54+4\cdot36)=2{,}016$. Of the cases with activity on both sides, nine have at least one double trigger. Each contributes at most 36. The 16 choices with one active trigger on each side must therefore contribute at least
\[
             4{,}356-1{,}296-2{,}016-9\cdot36=720 .
\]

\newleaf
\section{The grid forces the matching}\label{grid}
What ties the 16 single-trigger cases together? Alice sees which of her triggers is active, but cannot see which of Bob's is active. We can therefore test her same choice against both of his positions.

Index the two entries of each grid by 1 and 2 in their displayed order. For $u=1,2$ let $G_u(X)_i$ be the symbol forbidden at $Y_i$ when only Alice's $i$th trigger is active and her other trigger equals $u$. Thus the two entries of $G_u$ concern different trigger choices. Define $H_v(Y)_j$ for Bob likewise.

\subsection*{An overlap bound with a rigid equality case}
Each of these 16 cases again contributes 27 plus an overlap. Fix $i,u,v$, and fix the entry of $Y$ other than $i$ at $t$. For $k\in D$ let $Y(k)$ have $i$th entry $k$ and other entry $t$, and put $p_k=H_v(Y(k))$. Summing the overlaps over both Bob positions $j$ at this $t$ gives
\begin{equation}\label{gridineq}
 \sum_{X\in D^2}\#\{j:X_j=(p_{G_u(X)_i})_j\}
        \ \le\ 3\cdot2+6=12 .
\end{equation}
Indeed Alice's failure determines $Y_i$, and the two Bob failures test the two entries against the selected point. Only the points $p_k$ can score two. There are $2\cdot2\cdot2\cdot3=24$ choices of $i,u,v,t$. The resulting upper bound is $16\cdot27+24\cdot12=720$. By \S\ref{balance} every bound is tight, including the separate bounds of 36.

Equality needs three distinct points, each selecting itself. Otherwise there are fewer than three scores of two. At $X=H_v(Y)$ we get $G_u(H_v(Y))_i=Y_i$ for both $i$ and all $u,v,Y$. Hence $G_uH_v$ is the identity. The grids have equal finite size, so both $H_v$ coincide with one bijection $H$, and both $G_u$ with its inverse $G$.

\subsection*{Preservation of lines}
Let $Y,Y'$ differ in one entry. In \eqref{gridineq} take their common position as $i$ and $t$ from the other position of $Y'$. Then $X=H(Y)$ lies outside the three points by injectivity. It selects $H(Y')$ since $G(X)_i=Y'_i$. It must score exactly one. Thus $H$ preserves adjacency. Any three distinct pairwise adjacent points lie on a grid line. Disjoint lines remain disjoint and intersecting lines still intersect. So $H$ permutes the directions and acts by a separate symbol permutation on each axis.

\subsection*{Both triggers active}
Let $H_0(Y)$ give Bob's forbidden symbols when both triggers are active. Each $Y$ leaves four choices of $X$ differing from $H_0(Y)$ in both entries. To attain 36 wins, all four must pass each Alice single constraint. Thus $G(X)$ differs from $Y$ in both entries. As $H$ relabels the grid, these are exactly the four points differing from $H(Y)$ in both entries. Their projections identify both omitted symbols. Hence $H_0=H$ and by exchange $G_0=G$.

\subsection*{Recovering the two blocks}
Each entry of $G$ now has the form $\pi(x_j)$ for a different coordinate $j$ of $X$, with inverse entry $\pi^{-1}(y_i)$ in $H$. The same formulas hold at double triggers. Thus \eqref{events} gives the block failures of \S\ref{blocks}. On $i$, subtract the canonical square with all columns $e_{a_i}$ from $M$. This change has even rows and columns. It recovers Alice's words as well, because all intersection failures agree. Exchange and complement for $j$. Reconstruction in \S\ref{count} now gives the count and unique partners, completing Proof II.\hfill$\square$

\newleaf
\section{What an optimal strategy reveals}\label{consequences}
A single optimal answer table determines the other table. Even if both tables are hidden, the input pairs on which they win reveal much of the same information.

\subsection*{Fixed-question scores}
For either player in a deterministic optimum, the 81 questions split according to the number of opposing questions on which the team wins.
\begin{RDTable}
\setlength{\tabcolsep}{12pt}
\begin{tabular}{lrrr}
\RDTableHead
\textbf{Wins at a fixed question}&36&48&64\\ \hline
Number of questions&9&36&36\\ \hline
\end{tabular}
\end{RDTable}
In one block three questions give six wins and six give eight. Multiply across blocks. A randomized optimum selects optimal table pairs almost surely. The matching may vary with the random seed. Uniform shared translations of both questions, with answer positions relabelled accordingly, make success equally likely at every input pair.

Exactly 96 of the 8,736 patterns in Lemma~\ref{patterns} occur at a fixed copy. The partner symbol takes each value nine times on the active line, so $n=(9,9,9)$. Conversely either direction and any of the 48 reference squares are possible. Match the active symbol in the canonical block. Its reference differs from the desired square by a matrix with even rows and columns.

\subsection*{Reading the matching from wins alone}
Suppose only the set of won input pairs is known. Project it onto the questions of any two copies. A true block has 66 pairs in the projection, each with 66 winning extensions. For a crossed choice each fixed cell in one copy has six or eight winning extensions in its own block by the failure formula in \S\ref{blocks}. All 81 projected pairs therefore occur. This distinguishes the matching.

For a true block, project its 15 losing pairs onto $(x_j,y_i)$ and $(x_i,y_j)$. The first projection has three points, the graph of $\pi$. The other consists of five points, the union of row $a$ and column $b$. The unequal sizes identify the direction. This recovers the entire family description except for the even matrix changes, which preserve every win. Each block has $2\cdot3^2\cdot6=108$ unshifted choices. Thus there are $3\cdot108^2=34{,}992$ distinct win sets, each shared by exactly $16^4$ labelled optimal pairs.

\subsection*{Why a paired strategy maximizes on every plane}
One can now recover Lemma~\ref{saturation} from Proof II on \emph{any} nine-set with the pairwise projection property. The target symbols run through $D^2$, giving 484 wins. Fix $x$ and undo common shifts. In block $i\to j$ Alice's canonical answer on $j$ loses only at $(y_i,y_j)=(\pi(x_j),b)$. Any other even line changes two bits. Changing the bit at $b$ gives two losses there and three elsewhere. Leaving it unchanged gives seven losses.

On an inactive row of $i$, Alice wins everywhere and changing her line loses six times. At $x_i=a$ she loses at least one three-point fibre of $y_i$. The canonical choice takes the fibre through the block's single loss on $j$.

With both sources active the two required fibres meet once, forcing five losses, attained. With fewer active sources the canonical union has at most four points, so changing a target or inactive source cannot help. With one active source the only possible improvement would put both single losses on one fibre. Its own block's loss already fixes that fibre to be the canonical one.

Thus the actual reply maximizes on each such set with Bob fixed. There may still be ties on a set even though the full reply is unique.

\newleaf
\section{Scope and comparisons}\label{scope}
\subsection*{What changes between three and four copies?}
For three copies the maximum $528=66\cdot8$ is attained by a block and a single square \cite[Theorem 1]{three}. The case $t=0$ of Lemma~\ref{del} also gives the upper bound. Yet the value alone conceals another possibility. Play a block on 1 and 2. On copy 3 Alice's rows in order are $000,000,110$. Bob plays $001$ at columns 0 and 1. At column 2 let him play
\[
                             e_{(y_1+y_2)\bmod 3}.
\]
The first two columns agree with Alice's columns. Her last column is $000$, so the moving unit vector misses precisely one cell for each fixed pair of block questions. The total is still 528. Bob's third answer depends on all three symbols, so no partition into a pair and a singleton can give these tables. Relabelling symbols or adding common shifts cannot remove dependence on either of the two other symbols. Taking $e_0$ at column 2 instead gives the same Alice table a different optimal partner. Both freedoms disappear at four copies.

\subsection*{The four-copy conclusion}
At three copies Bob can move the error on the last square using both block questions. At four, equality in \eqref{gridineq} forces inverse grid maps, and the double triggers leave them unchanged. Even an answer on a question that loses elsewhere is subject to the distance argument of \S\ref{counts}.

Araújo, Hirsch and Quintino \cite[\S4.1, immediately before Result~1]{AHQ} discussed a conditional exponential bound for winning every copy. At four it would give their paired lower bound. Theorem~\ref{value} settles this finite case. Concatenating blocks gives lower bounds at greater lengths. Neither proof supplies corresponding upper bounds there.

\subsection*{Related methods}
Raz's parallel repetition theorem \cite[Theorem~1.1]{Raz} gives exponential decay for this finite two-player game since its one-copy value is below one. A rate alone would leave the finite equality question open. For the parity obstruction and the game see \cite{Mermin,Peres} and \cite[preprint, Definition~1]{AW}. The rigidity theorem of \cite{CN} concerns near-perfect quantum play. Our classification makes no quantitative claim about near-optimal play.

Affine partitions occur in GHZ repetition \cite[pp.~62:10--11]{GHZ}. Here we restrict just Bob, preserve every pairing and test the compatibility of Alice's replies. For rectangle restrictions see fortification \cite[Definition~3.1]{Mos} and the truncated boards of \cite[\S III]{MB}. Proof II extends the count and partition argument of \cite[\S\S2--4]{three} by controlling arbitrary deletions and recovering actual failure events from equality in the count bound.

\subsection*{Limits of formal verification}
In a separate pilot with Lean 4.36.0-rc1, OpenAI Codex checked the following statements. \file{FourGame.four\_of\_two\_planes} derives $W\le4{,}356$ \emph{assuming} the universal bound 968 on $T$. Two restricted bounds allow Alice all her legal answers.

On $P$, \file{SquarePilot.Actual.fixed\_prefix} gives at most 489 wins when Bob's first three lines are $001$ at every point. On $T$, \file{PairInput.branch} gives at most 954 wins for one prescribed Bob restriction, with an example in \file{PairInput.concrete}.

The pilot files are separate from the companion. The pilot did not prove the universal premise or formally verify either main theorem.

\newleaf
\section{Checking the proofs}\label{checks}
Use the companion to this version. Its verification code and reference outputs are identical to those of Preprint v1.0 \cite{four}, also available at \href{https://github.com/debussie/magic-square-four-copies/tree/ffc4e936769e7983be9097adb4a72e55af30ea90}{GitHub, commit \file{ffc4e936}}. The file \file{Coverage.md} connects each finite test to the proof.

Use a 64-bit system, Python 3.9 or later with assertions enabled and a C++17 compiler such as Clang or GCC supporting population-count and trailing-zero intrinsics. From the companion directory run
\begin{center}
\file{python3 verify.py -{}-all-orders}
\end{center}
The driver compiles locally, regenerates intermediate data and compares outputs byte for byte with \file{expected/}. Score comparisons use integers. For just one proof use \file{-{}-route plane} or \file{-{}-route deletion}. To skip classification use \file{-{}-value-only} in place of \file{-{}-all-orders}.

\begin{RDTable}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lll}
\RDTableHead
\textbf{Claim}&\textbf{Proof I}&\textbf{Proof II}\\ \hline
Upper bound&\file{clique}, \file{align} at 969&\file{direct}, \file{replay}\\
Equality restriction&\file{align} at 968&\file{retained}, \file{compare\_counts}\\
Exhaustion&\file{equality}, \S\ref{count}&Trigger and grid arguments, \S\S\ref{balance}--\ref{grid}\\
Plane maximization&Three translates and \file{align}&Direct fibre argument, \S\ref{consequences}\\ \hline
\end{tabular}
\end{RDTable}
Proof I needs the plane spectrum and relative labels. Proof II needs the full rectangle table and both orientations of the deletion bound. Neither enumeration takes results from the other. Both use the same model, construction and one-table reconstruction. The implementations share an investigator and computing environment.

\subsection*{Additional checks and their limits}
The second spectrum calculation starts from odd columns. The order check restores all $6^4$ partner orders including repetitions. The driver compares completions, scores all 108 and reconstructs each side from the other. Starting instead from the $34{,}992$ unshifted pairs gives the same 108 normalized Bob tables, each 324 times.

\file{audit\_bounds} checks the size tables and the strict filter by fixing Bob's counts first and taking every qualifying combination of Alice rows. At $t=3$, 288 of 496 surviving pairs score below the best row sum at their fixed Bob counts. Keeping only maximizers would lose them. At least five inputs per group with at most two departures let the program recover a required reference by bitwise majority.

\file{scalar} compares sample calculations with literal lines. At three and four omissions \file{audit24} allows every Alice reply and tests $246^3$ ordered triples of references and change lists with at most one change per copy. That checks a family. The separate argument in \S\ref{filter} covers both cases without the strict filter.

\file{opposite} recovers the entire count list in reverse orientation using the same $U_3$. Further checks cover the three-copy examples, 72 grid bijections among $9!$ permutations, attainable count patterns and distinct win sets. For a paired representative \file{nines} tests all 256 replies per question on each of the 72 nine-sets with the projection property, in both directions.

A successful run reproduces the finite calculations. Whether they cover every strategy depends on the mathematical arguments above.

\newleaf
\section*{Contributions, tools and review}
\begingroup\small
Kenny Choi selected the problem, directed the study, managed the outside conversations and endorsed the value and classification as computer-assisted results. AI assistance was substantial.

OpenAI Codex (GPT-6 family, working name Astra) developed the deletion bound before seeing the other discovery reports. After exposure it implemented the plane method, derived the extension and counting proof, developed the deletion equality check and completed the grid argument. It searched the literature, wrote and tested the software and manuscript, and carried out this revision and self-audit.

Two AI discovery reports came through the author. The report with an archive supplied the translated planes, quotient and compatibility argument and disclosed awareness of a three-copy question. The other used signs and highlighted the $24\times27$ restriction. The external working names were Fable and Neon. The mapping to discovery reports and exact builds are unconfirmed. Two later value challenges and critiques included one disclosure of an index entry suggesting 529 at three copies.

The classification challenges gave the value and withheld the solution. Both reports analyzed optimal blocks. They contributed the balanced grid idea and a proposed count of win sets. Neither excluded every other optimum. One reported a three-copy index entry mentioning 529. The other, on retry, disclosed prior values and session summaries about three and four copies, including the given maximum.

Those two conversations then reviewed an earlier manuscript and code with the solution visible. One supplied deletion code. The other reported partial, time-limited reruns. The critiques prompted inclusion of an existing second spectrum calculation and further deletion checks. A sample of 96 patterns motivated the exact result in \S\ref{consequences}. The critiques did not cover this revision. There has been no formal peer review.

\endgroup
\begingroup
\small
\noindent\copyright\ 2026--2027 Kenny Choi \quad \href{https://orcid.org/0009-0005-0184-8323}{ORCID 0009-0005-0184-8323} \quad
Paper \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} \quad Companion software MIT

\endgroup
\end{document}